\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx,etoolbox,float}
\usepackage[dvipsnames,table]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage{enumitem}
\usepackage{longtable}
\usepackage[section]{placeins}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\numberwithin{equation}{section}
\newcommand{\resultref}[1]{\hyperref[#1]{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\prooflink}[1]{\hyperref[#1]{proof, p.~\pageref*{#1}}}
\newcommand{\readinglink}[2]{\hyperref[#1]{\textcolor{Blue}{#2}}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\op}{\mathrm{op}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\one}{\mathbf 1}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\short}{short}
\DeclareMathOperator{\ran}{ran}

\newcommand{\cx}{\preceq_{\rm cx}}

\subjclass[2020]{Primary 60E15, 52B05; Secondary 15A42, 81P45, 05B35}
\keywords{Brascamp--Lieb inequality, constrained rounding, matrix concavity,
relative entropy, matroid, operator-monotone function}
\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}

\title[Rounding and the cost of continuity]{Matrix Brascamp--Lieb inequalities, constrained rounding and the cost of continuity}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Matrix Brascamp--Lieb inequalities, constrained rounding and the cost of continuity}}

\begin{document}
\begin{abstract}
We characterize the weighted Brascamp--Lieb inequalities preserved by vertex rounding at every prescribed mean. For affine finite-alphabet observations, their weights must sum to at most one on the observations changed by each edge. One finite kernel realizes all admissible weights, all matrix sizes and all positive matrix tests, together with quantum entropy inequalities and a sharp observation-channel contraction. A block covariance inequality characterizes the continuous martingale version. For a prescribed terminal law the two problems separate. The exact
matrix region of a uniform linear code is its matroid independence
polytope. Continuous rounding over any finite field is equivalent to the existence of a short word in every nonzero puncturing. The optimal
common weights can differ by a factor linear in the dimension.
On every binary polytope, we use this criterion to construct laws with prescribed operator-monotone physical covariance profiles and the same matrix comparisons. One positive linear risk requires a single resolvent, or two when the information weight is fixed. Hard-event selection and restoration of the prescribed mean cost only the logarithm of the reciprocal selection probability in the information inequalities.
\end{abstract}
\maketitle

{\small\tableofcontents}
\clearpage
\begin{table}[H]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{.25\textwidth}X p{.17\textwidth}@{}}
\toprule
Hypothesis & Conclusion & Proof\\\midrule
Affine categorical observations on a polytope
& Weighted edge criterion $\Longleftrightarrow$ matrix, entropy and covariance inequalities
& \hyperref[thm:edge]{Theorem A}, \proofref{sec:finite}\\
Continuous probability-vector martingale
& Necessary and sufficient local covariance cone; all matrix tests on one law
& \hyperref[thm:local]{Theorem B}, \proofref{sec:local}\\
The common finite or continuous law
& Quantum relative entropy; sharp observation-channel coefficient; post hoc weights
& \hyperref[thm:quantum]{Theorem~\ref*{thm:quantum}}, \proofref{sec:information}\\
A binary polytope and a physical map
& Every normalized operator-monotone covariance profile, with the same matrix comparisons
& \hyperref[thm:profile]{Theorem C}, \proofref{sec:profiles}\\
One physical risk, with or without a fixed information weight
& One resolvent or a mixture of two suffices
& \hyperref[cor:optimization]{Corollary~\ref*{cor:optimization}}, \proofref{sec:optimization}\\
A common hard event of probability $\alpha$
& Prescribed-mean repair with information defect $\log(1/\alpha)$
& \hyperref[thm:repair]{Theorem~\ref*{thm:repair}}, \proofref{sec:repair}\\

Prescribed uniform linear code
& Static weights form a matroid polytope. Continuous rounding is equivalent to a short word in every nonzero projection.
& Theorems~\ref{codes:static} and~\ref{codes:peel}, \proofref{sec:codes}\\
\bottomrule
\end{tabularx}
\caption{The edge criterion determines which inequalities can survive every prescribed mean. The local criterion also permits the covariance to be chosen for a physical objective.}
\label{tab:results}
\end{table}

\section{The edge and covariance criteria}
Let $P$ be a compact polytope. For finite sets $S_j$, let
\begin{equation}
 p_j:P\longrightarrow\Delta(S_j),\qquad
 p_j(v)=e_{\ell_j(v)}\quad(v\in\operatorname{vert}P),
 \label{eq:observations}
\end{equation}
be affine. The maps need not distinguish the vertices. A vertex law
$V$ with mean $x$ has label marginals $p_j(x)$ for
$Y_j=\ell_j(V)$. For an edge $e=[u,v]$, put
\begin{equation}
 B_e=\{j:\ell_j(u)\ne\ell_j(v)\},\qquad
 \mathcal C=\left\{c\ge0:\sum_{j\in B_e}c_j\le1
                       \text{ for every edge }e\right\}.
 \label{eq:weight-polytope}
\end{equation}
Zero weights mean that the observation is omitted. Throughout,
$H(\mu)=-\sum_v\mu(v)\log\mu(v)$ and
$D(\nu\Vert\mu)=\sum_v\nu(v)\log(\nu(v)/\mu(v))$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \fill[Pale,rounded corners] (-.35,-.6) rectangle (6.05,3.25);
 \fill[Pale,rounded corners] (6.35,-.6) rectangle (13.0,3.25);
 \node[anchor=west,font=\bfseries\color{Ink}] at (0,2.9) {A feasible edge};
 \draw[very thick,Teal] (.5,1.5)--(5.15,1.5);
 \fill[Teal] (.5,1.5) circle(.055) (5.15,1.5) circle(.055);
 \node[above] at (.5,1.6) {$u$};\node[above] at (5.15,1.6) {$v$};
 \node[below,align=center] at (.5,1.3) {$({\color{Blue}a},{\color{Purple}b},c)$};
 \node[below,align=center] at (5.15,1.3) {$({\color{Blue}a'},{\color{Purple}b'},c)$};
 \node[fill=white,rounded corners,inner sep=6pt] at (2.85,.1)
      {$c_1+c_2\le1$};
 \node[anchor=west,font=\bfseries\color{Ink}] at (6.7,2.9) {Every matrix test, one law};
 \node[align=center,text width=5.7cm] at (9.7,1.65)
   {$\displaystyle\E\tr e^{J+\sum_jc_j\log F_j(Y_j)}$\\[8pt]
    $\displaystyle\le\tr e^{J+\sum_jc_j\log\E F_j(Y_j)}$};
 \node[fill=white,rounded corners,inner sep=6pt] at (9.65,.1)
   {$U\preceq\operatorname{blockdiag}(U_{jj}/c_j)$};
 \draw[->,thick,Ink] (5.7,1.55)--(6.65,1.55);
\end{tikzpicture}
\caption{Only the observations changed by a move use its weight budget.
The same criterion controls a finite edge move and the covariance of
a continuous move. Alphabet size and matrix size do not enter.}
\label{fig:edge-matrix}
\end{figure}

\Needspace{13\baselineskip}
\begin{maintheorem}[The weighted edge criterion]\label{thm:edge}
For fixed positive weights $c_j$, the following all-start requirements
are equivalent to $c\in\mathcal C$. For every $x\in P$, there is a
vertex law $\mu_x$ with mean $x$ satisfying any one of:
\begin{align}
 \Cov\bigl((e_{Y_j})_j\bigr)
 &\preceq\operatorname{blockdiag}_j
       \frac{\diag p_j(x)-p_j(x)p_j(x)^*}{c_j};
       \label{eq:categorical-cov}\\
 \E\exp\sum_jg_j(Y_j)
 &\le\prod_j\left(\sum_a p_j(x)_a e^{g_j(a)/c_j}\right)^{c_j}
                 &&\text{for all real }g_j;\label{eq:scalar-bl}\\
 D(\nu\Vert\mu_x)&\ge\sum_jc_jD(\nu_{Y_j}\Vert p_j(x))
                 &&(\nu\ll\mu_x);\label{eq:classical-entropy}\\
 H(\mu_x)&\ge\sum_jc_jH(p_j(x));\label{eq:entropy-bound}\\
 \E\tr\exp\left(J+\sum_jc_j\log F_j(Y_j)\right)
 &\le\tr\exp\left(J+\sum_jc_j
                  \log\sum_a p_j(x)_aF_j(a)\right).
                  \label{eq:matrix-bl}
\end{align}
In \eqref{eq:matrix-bl}, the quantifiers include every matrix size,
every Hermitian $J$ and every positive definite matrix function $F_j$.

One kernel, depending only on $P$ and $x$, satisfies all these
inequalities for all admissible observations and weights together.
It makes at most $\dim F_P(x)$ moves and stays in the minimal face
$F_P(x)$. The comparisons hold conditionally after every move.
\end{maintheorem}

The same geometry appears infinitesimally. Let $Z_t$ be a continuous
martingale whose blocks $Z_j(t)$ lie in $\Delta(S_j)$ and whose
terminal blocks are $e_{Y_j}$. Write $U\,dt=d\langle Z\rangle$;
a common increasing clock can replace $dt$.

\begin{maintheorem}[The local matrix criterion]\label{thm:local}
The matrix potentials
\begin{equation}
 \Phi(z)=\tr\exp\left(J+\sum_jc_j
                      \log\sum_a z_{j,a}F_j(a)\right)
 \label{eq:matrix-potential}
\end{equation}
have nonpositive drift for all matrix tests if and only if
\begin{equation}
 \boxed{\quad
 U\preceq\operatorname{blockdiag}_j(U_{jj}/c_j).
 \quad}\label{eq:block-cone}
\end{equation}
A continuous martingale satisfying \eqref{eq:block-cone} therefore
obeys \eqref{eq:matrix-bl} at its terminal law, as well as the
conditional version at every stopping time. The conclusion permits
adaptive covariances and clocks. For a rank-one edge covariance,
\eqref{eq:block-cone} is precisely
$\sum_{j\in B_e}c_j\le1$.
\end{maintheorem}

\subsection{Attribution and scope}
Pipage rounding and the use of concave pessimistic estimators are
established methods. Harvey and Olver prove matrix concentration
for matroid pipage rounding by a different matrix-concavity theorem
\cite{HarveyOlver}. Lieb's trace concavity \cite{Lieb,Tropp}, its
spectral extension by Huang \cite{Huang}, and the Brascamp--Lieb
entropy dualities \cite{CCE,CarlenLieb,BSW} are the analytic inputs
used below. We prove the edge classification, its common-kernel
quantifiers and its local covariance form. The physical-profile
construction in Section~\ref{sec:profiles} uses that classification
to choose a continuous law for a second objective.

\section{A finite kernel for every admissible weight}\label{sec:finite}
\subsection{The weighted matrix concavity}
For positive definite matrices $A_j$, Hermitian $J$ and positive
weights with $\sum c_j\le1$, Lieb's theorem implies joint concavity of
\begin{equation}
 (A_j)_j\longmapsto\tr e^{J+\sum_jc_j\log A_j}.
 \label{eq:weighted-lieb}
\end{equation}
For completeness, the variational form is
\[
 \tr e^K=\sup_{R\succeq0}
       \{\tr(RK)-\tr(R\log R)+\tr R\}.
\]
With $K=J+\sum c_j\log A_j$, the expression inside the supremum is
\[
 \tr(RJ)-\sum_jc_jD_0(R\Vert A_j)
 -(1-\sum_jc_j)\tr(R\log R)+\tr R,
\]
where $D_0(R\Vert A)=\tr R(\log R-\log A)$.
Joint convexity of $D_0$ and convexity of $\tr R\log R$ make this
jointly concave in $R,(A_j)$. Partial maximization preserves
concavity. This also explains why the sum of the weights occurs.

\subsection{The walk and the converse}
At the current point $z$, choose any edge direction $d=v-u$ of its
minimal face. Move to an endpoint of the feasible line
$(z+\R d)\cap P$, with the two probabilities that preserve $z$.
Both endpoints lie in proper faces. Iteration is a finite
martingale, has at most $\dim F_P(x)$ moves, and ends at a vertex.

Put $A_j(z)=\sum_a p_j(z)_aF_j(a)$. Along the chosen line, $A_j$
is constant when $j\notin B_e$. Absorb those logarithms into $J$.
The remaining weights sum to at most one, so
\eqref{eq:weighted-lieb} makes $\Phi$ concave on the line.
The mean-preserving move decreases its conditional expectation.
At a terminal vertex $A_j(V)=F_j(Y_j)$; this proves
\eqref{eq:matrix-bl}. The moves used no observation, weight or test.
The same argument on every remaining face proves the conditional
statement and the common-kernel assertion.

Scalar tests give \eqref{eq:scalar-bl}. Differentiating twice at
zero gives \eqref{eq:categorical-cov}. The variational identity
\[
 D(\nu\Vert\mu)=\sup_g\{\E_\nu g-\log\E_\mu e^g\}
\]
shows that \eqref{eq:scalar-bl} and \eqref{eq:classical-entropy}
are equivalent, by optimizing each marginal test separately.
Tests tending to label indicators give, for every vertex $v$,
\begin{equation}
 \mu_x(v)\le\mu_x\{Y_j=\ell_j(v)\ \forall j\}
              \le\prod_jp_j(x)_{\ell_j(v)}^{c_j}.
 \label{eq:atom-bound}
\end{equation}
Averaging $-\log$ proves \eqref{eq:entropy-bound}, even if the
observations do not distinguish vertices.

For necessity, take the midpoint of an edge $[u,v]$. Its only
mean-preserving vertex law gives $u,v$ probability $1/2$ each.
Its entropy is $\log2$, whereas the $j$th marginal entropy is
$\log2$ when $j\in B_e$. The entropy requirement therefore
forces the edge criterion. For covariance, the nonzero blocks are
$d_j=e_{\ell_j(v)}-e_{\ell_j(u)}$, and the proposed domination
reduces on their one-dimensional ranges to
\[
 \one\one^*\preceq\diag_{j\in B_e}(1/c_j),
\]
which has the same criterion. The other requirements imply either
the covariance or entropy requirement, completing Theorem~\ref{thm:edge}.

\subsection{Symmetric spectral tests}\label{subsec:spectral}
The trace in \eqref{eq:matrix-bl} may be replaced by any
coordinatewise increasing, concave, symmetric function of the
eigenvalues of the positive exponential. This follows directly
from Huang's weighted-log concavity \cite[Theorem~2.6]{Huang}.
Here and below, this class includes
\[
 \varphi_k(A)=e_k(\lambda(A))^{1/k},\qquad1\le k\le d,
\]
where $e_k$ is the elementary symmetric polynomial.
It also follows from trace comparisons for every added Hermitian
$J$, a fact useful for continuous processes. For every $k$,
Huang's variational formula \cite[Lemma~2.9]{Huang} writes the
sum of the $k$ smallest eigenvalues of $e^Z$ as
$\inf_L\tr e^{L+Z}$ over the stated rank-penalty family.
Thus a trace comparison for all $L+J$ bounds every such expected
sum. Each lower partial sum of the expected spectrum is bounded
by the corresponding sum of the comparison spectrum. Increasing
concave symmetric functions respect these inequalities; Jensen's
inequality then gives the assertion for $\varphi$.

\section{Continuous martingales and their covariance cone}\label{sec:local}
\subsection{The Hessian calculation}
First use binary coordinates. Set
\[
 A_i(z)=(1-z_i)F_i(0)+z_iF_i(1),\quad B_i=F_i(1)-F_i(0),\quad
 K=J+\sum_ic_i\log A_i.
\]
Let $L_i=D\log A_i[B_i]$, $M_i=D^2\log A_i[B_i,B_i]$.
The Hessian of the convex function $K\mapsto\tr e^K$ gives a
positive semidefinite Gram matrix
\[
 G_{ij}=D^2\tr e^K[L_i,L_j].
\]
Freeze $K-\log A_i$ and apply coefficient-one Lieb concavity to
$A_i+tB_i$. Its second derivative says
\begin{equation}
 G_{ii}+\tr(e^KM_i)\le0.\label{eq:liebhessian}
\end{equation}
Writing $C=\diag(c_i)$, the covariance inequality gives
$CUC\preceq\diag(c_iU_{ii})$. Its trace pairing with $G\succeq0$
therefore yields
\begin{align*}
 D^2\Phi[U]
 &=\langle CUC,G\rangle+\sum_ic_iU_{ii}\tr(e^KM_i)\\
 &\le\sum_ic_iU_{ii}\{G_{ii}+\tr(e^KM_i)\}\le0.
\end{align*}
The matrices $F_i(0),F_i(1)$ need not commute. Their noncommuting
logarithmic derivatives occur inside the coefficient-one
inequality \eqref{eq:liebhessian}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
 \node[draw=Teal,very thick,rounded corners,fill=Pale,text width=5.6cm,
       align=center,inner sep=10pt] (gram) at (0,0)
 {$G_{ij}=D^2\tr e^K[L_i,L_j]\succeq0$\\[6pt]
  $\langle CUC,G\rangle\le\sum_i c_iU_{ii}G_{ii}$};
 \node[draw=Purple,very thick,rounded corners,fill=Pale,text width=5.6cm,
       align=center,inner sep=10pt] (lie) at (7.0,0)
 {$A\mapsto\tr e^{H+\log A}$ is concave\\[6pt]
  $G_{ii}+\tr(e^KM_i)\le0$};
 \node[draw=Ink,thick,rounded corners,fill=white,inner sep=9pt] (drift)
       at (3.5,-2.05)
 {$\displaystyle D^2\Phi[U]\le
      \sum_i c_iU_{ii}\{G_{ii}+\tr(e^KM_i)\}\le0$};
 \draw[->,thick,Teal] (gram.south)--(drift.north west);
 \draw[->,thick,Purple] (lie.south)--(drift.north east);
\end{tikzpicture}
\caption{The covariance cone bounds the positive exponential Hessian
by its diagonal blocks. Lieb concavity cancels each block against
the second derivative of the logarithm. This is the step that
permits arbitrary positive matrix functions.}
\label{fig:hessian}
\end{figure}

For categorical coordinates, index the logarithmic derivatives by
$(j,a)$. Within block $j$, coefficient-one Lieb concavity makes
its full Hessian negative semidefinite. Pair that block with
$U_{jj}\succeq0$. The Gram matrix remains positive, while
\[
 CUC\preceq\operatorname{blockdiag}_j(c_jU_{jj}),
 \qquad C=\operatorname{blockdiag}_j(c_jI).
\]
The same calculation proves sufficiency of \eqref{eq:block-cone}.
For necessity, take scalar matrix tests that equal one at the
current point, with arbitrary scalar directional derivatives
$v_{j,a}$. Their second-order drift is the quadratic form of
$CUC-\operatorname{blockdiag}_j(c_jU_{jj})$.
Every admissible tangent direction is tested. Constants in a
simplex block lie in the kernel of both sides. Nonpositivity for
all tests gives the cone inequality.

Every $A_j$ remains uniformly positive on the compact product of
simplices, so $\Phi$ and its derivatives are bounded. Localization
and optional stopping prove Theorem~\ref{thm:local}, including
boundary faces and arbitrary increasing clocks.
At a rank-one covariance $dd^*$, each changed block has rank one.
Restricting to these ranges reduces the cone to the same
$\one\one^*\preceq\diag(1/c_j)$ calculation as before.

\subsection{Discrete approximations}\label{subsec:mesh}
The local theorem also passes through a vanishing martingale mesh.
Suppose each centered step $\Delta Z$ has length at most $h$ and
conditional covariance in the cone. For a fixed $C^3$ matrix
potential on the compact domain,
\[
 \E[\Phi(Z+\Delta Z)-\Phi(Z)\mid Z]
 \le C_\Phi h\,\E[\|\Delta Z\|^2\mid Z].
\]
For a cube martingale the sum of the expected squared increments
is at most $n$, by the martingale isometry. Continuous phases and
finite mean-preserving edge moves decrease the same potential.
Hence the total error is at most $C_\Phi hn$. A convergent
subsequence of terminal laws on the finite vertex set retains
all tests: the subsequence is chosen for the laws, after which
each fixed continuous test passes to the limit. No countability
restriction on the family of matrix tests is needed.

\section{Information and matrix consequences on the same law}
\label{sec:information}
\subsection{Quantum relative entropy}
For positive matrices of equal trace, write
$D(R\Vert S)=\tr R(\log R-\log S)$ with its usual support
convention. A classical--quantum state has positive blocks
$\rho_v$, with $\tr\sum_v\rho_v=1$. Its quantum marginal is
$\rho_Q=\sum_v\rho_v$.

\begin{theorem}[Quantum information]\label{thm:quantum}
Every law satisfying \eqref{eq:matrix-bl}, finite or continuous,
satisfies
\begin{equation}
 D(\rho_{VQ}\Vert\mu\otimes\rho_Q)
 \ge\sum_jc_jD(\rho_{Y_jQ}\Vert p_j(x)\otimes\rho_Q)
 \label{eq:quantum-bl}
\end{equation}
for every finite quantum system and every state supported on
$\supp\mu$. If the classical marginal is $\mu$, then
\begin{equation}
 \sum_jc_jI(Y_j:Q)\le I(V:Q).
 \label{eq:mutual-information}
\end{equation}
The all-start existence of \eqref{eq:quantum-bl} is equivalent
to the weighted edge criterion.
\end{theorem}
\begin{proof}
Delete labels of zero marginal probability. For positive blocks,
set $\rho_{j,a}=\sum_{v:\ell_j(v)=a}\rho_v$ and use
\[
 F_j(a)=\rho_{j,a}/p_j(x)_a,\qquad
 J=(1-\sum_jc_j)\log\rho_Q.
\]
The right side of \eqref{eq:matrix-bl} is $\tr\rho_Q=1$.
Gibbs' variational formula, with reference $\mu\otimes\rho_Q$,
then gives \eqref{eq:quantum-bl}. This is the matrix
Brascamp--Lieb entropy duality \cite{CarlenLieb,BSW} in the
present finite setting. For singular blocks, replace
$\rho_v$ by $(1-\delta)\rho_v+\delta\mu(v)I/d$ and let
$\delta\downarrow0$. Entropy and cross-entropy converge on the
fixed finite supports. Setting the quantum system to dimension
one gives \eqref{eq:classical-entropy}, which proves necessity.
For classical marginal $\mu$, the divergences in
\eqref{eq:quantum-bl} are the displayed mutual informations.
\end{proof}

The reference quantum marginal in \eqref{eq:quantum-bl} is the
input's own marginal. The statement also permits an input
coherent in the vertex register: dephase that register first.
The coordinate observations and quantum marginal stay the same,
while data processing can only decrease the input divergence.

\begin{corollary}[Sharp coordinate-observation contraction]
\label{cor:channel}
Choose $J_0\sim\pi$ independently and reveal $(J_0,Y_{J_0})$.
For the common finite kernel, the best contraction coefficient
uniformly over all prescribed means is
\begin{equation}
 t_\pi=\max_e\sum_{j\in B_e}\pi_j.
 \label{eq:channel-constant}
\end{equation}
More precisely, output relative entropy relative to the observed
reference $\mu\otimes\rho_Q$ is at most $t_\pi$ times the input
relative entropy. The same kernel works for every $\pi$.
\end{corollary}
\begin{proof}
For $t_\pi>0$, use $c_j=\pi_j/t_\pi$ in
\eqref{eq:quantum-bl}; zero weights follow by limits.
The output divergence is $\sum_j\pi_j$ times the corresponding
marginal divergence. If $t_\pi=0$, every observed label is
constant and the output divergence is zero. At the midpoint of
an edge attaining the maximum, take a point mass on one endpoint
and a trivial quantum system. Input divergence is $\log2$ and
output divergence is $t_\pi\log2$, proving sharpness.
\end{proof}

\begin{research}
For which nonlinear observations of a binary polytope does the weighted edge condition alone characterize the full matrix Brascamp--Lieb region?
\end{research}

\subsection{Weights chosen after rounding}
Because one law works for every $c\in\mathcal C$, its entropy
satisfies the linear-programming identity
\begin{equation}
 H(\mu_x)\ge\max_{c\in\mathcal C}\sum_jc_jH(p_j(x))
 =\min_{\lambda_e\ge0}
 \left\{\sum_e\lambda_e:
       \sum_{e:j\in B_e}\lambda_e\ge H(p_j(x))\right\}.
 \label{eq:entropy-lp}
\end{equation}
Observations constant on $P$ have zero entropy and may be removed.
For every fixed scalar test, the right side of
\eqref{eq:scalar-bl} can likewise be minimized over $c$ after
the law has been chosen.

In the binary case write
\begin{equation}
 b(p)=\frac{1-2p}{2\log((1-p)/p)},\quad b(1/2)=1/4,
 \quad b(0)=b(1)=0.
 \label{eq:bernoulli-scale}
\end{equation}
The optimal Bernoulli exponential inequality \cite{Schlemm} is
\[
 (1-p)e^{-pt}+pe^{(1-p)t}\le e^{b(p)t^2/2}.
\]
Thus the common law satisfies
\begin{equation}
 \E e^{\langle\theta,X-x\rangle}
 \le\prod_i\{(1-x_i)e^{-x_i\theta_i/c_i}
             +x_ie^{(1-x_i)\theta_i/c_i}\}^{c_i}
 \le e^{\frac12\sum_i b(x_i)\theta_i^2/c_i}.
 \label{eq:bias-mgf}
\end{equation}
Since $X-x\in H$, minimize the last quadratic form over
$\theta+H^\perp$. Its covariance matrix is
\begin{equation}
 D_{b,H}=\short_H\diag(b(x_i)/c_i),
 \label{eq:short-bias}
\end{equation}
the largest positive matrix below the diagonal matrix with range
in $H$. The subgaussian convex-order theorem of Liu and van Handel, in the
form proved by Song and Talagrand \cite[Theorem~0.1]{SongTalagrand} gives
$X-x\cx C_{\rm sg}N(0,D_{b,H})$.
The scale $b(p)\asymp1/\log(1/\min(p,1-p))$ near the boundary
is forced by each Bernoulli marginal.

For $a_i\ge0$, the weight optimization has a useful dual form:
\begin{equation}
 \inf_{c\in\mathcal C,\ c_i>0}\sum_i\frac{a_i}{c_i}
 =\max_{\pi\in\Delta(\text{edges})}
      \left(\sum_i\sqrt{a_i\PP_\pi\{i\in B_e\}}\right)^2.
 \label{eq:weight-dual}
\end{equation}
Indeed, introduce multipliers $\lambda_e$ for the edge
inequalities. Minimizing in $c_i$ gives
$2\sum_i\sqrt{a_i\sum_{e:i\in B_e}\lambda_e}-\sum_e\lambda_e$.
Write $\lambda=t\pi$ and maximize in $t\ge0$.
Strict feasible positive weights give strong duality; vanishing
$a_i$ follow by limits. Apply \eqref{eq:weight-dual} with
$a_i=b(x_i)\theta_i^2$.

\subsection{Noncommutative exponential bounds}
For Hermitian matrices $T_i$ and every fixed Hermitian $J$,
choose $F_i(s)=e^{sT_i/c_i}$ in the matrix comparison. Then
\begin{align}
 \E\tr e^{J+\sum_i(X_i-x_i)T_i}
 &\le\tr\exp\left(J+\sum_i
   \{c_i\log[(1-x_i)I+x_ie^{T_i/c_i}]-x_iT_i\}\right)\\
 &\le\tr\exp\left(J+\frac12\sum_i\frac{b(x_i)}{c_i}T_i^2\right).
 \label{eq:matrix-mgf}
\end{align}
The second inequality follows by scalar functional calculus for
each $T_i$, then monotonicity of the trace exponential. Both
inequalities hold for every increasing concave symmetric
spectral test from Section~\ref{subsec:spectral}.

For $Y=\sum_i(X_i-x_i)A_i\in\mathbb F^{a\times b}$, apply
\eqref{eq:matrix-mgf} to the self-adjoint dilations
$\left(\begin{smallmatrix}0&A_i\\A_i^*&0\end{smallmatrix}\right)$.
This keeps the left and right variance matrices
\[
 V_L=\sum_i\frac{b(x_i)}{c_i}A_iA_i^*,\qquad
 V_R=\sum_i\frac{b(x_i)}{c_i}A_i^*A_i
\]
together. In particular,
\begin{equation}
 \PP\{\|Y\|_{\op}\ge t\}
 \le\inf_{\theta>0}
 \frac{\tr e^{\theta^2V_L/2}+\tr e^{\theta^2V_R/2}-(a+b)}
      {2\cosh(\theta t)-2}.
 \label{eq:rectangular-tail}
\end{equation}
For $1\le k\le\min(a,b)$, the spectral extension also gives
\begin{equation}
 \PP\left\{\sum_{j=1}^k s_j(Y)\ge t\right\}
 \le\inf_{\theta>0}e^{-\theta t/k}
 e_k\!\left(\lambda\left(e^{\theta^2(V_L\oplus V_R)/2}\right)\right)^{1/k}.
 \label{eq:kyfan-tail}
\end{equation}
Here the $k$ largest dilation eigenvalues are the first $k$
singular values of $Y$, and their exponential product is one
summand of $e_k$. These are simultaneous comparisons of one law;
the physical matrices and target ranks are selected afterward.

\begin{corollary}[Hilbert--Schmidt coefficients]\label{cor:compact-tail}
Let $A_i:\mathcal H_R\to\mathcal H_L$ be Hilbert--Schmidt
operators, and put $Y=\sum_i(X_i-x_i)A_i$ and
$V_L=\sum_i b(x_i)A_iA_i^*/c_i$,
$V_R=\sum_i b(x_i)A_i^*A_i/c_i$.
Every common finite or continuous law above satisfies
\begin{equation}\label{eq:compact-cosh}
 2\E\sum_{k\ge1}\{\cosh(\theta s_k(Y))-1\}
 \le\tr(e^{\theta^2V_L/2}-I)+\tr(e^{\theta^2V_R/2}-I).
\end{equation}
Both sides are finite. Dividing the right side by
$2(\cosh(\theta t)-1)$ and minimizing over $\theta>0$ bounds
$\PP(\|Y\|_{\op}\ge t)$. This retains the full variance spectra
when either Hilbert space is infinite dimensional.
\end{corollary}
\begin{proof}
Compress the finite coefficient tuple by finite-rank domain and
range projections tending strongly to the identities on its
separable support. The compressed coefficients tend in $S_2$
to $A_i$, and their variance operators tend in $S_1$, since
\[
 \|CC^*-BB^*\|_{S_1}\le
       (\|C\|_{S_2}+\|B\|_{S_2})\|C-B\|_{S_2}.
\]
Their operator norms remain bounded. Duhamel's formula gives
$\|e^{uV}-e^{uW}\|_{S_1}\le ue^{uM}\|V-W\|_{S_1}$ for
positive $V,W$ of norm at most $M$. Hence both traces converge.
Each numbered singular value of the compressed output converges;
Fatou's lemma gives \eqref{eq:compact-cosh}. Finiteness follows
from $\cosh(\theta s)-1\le C_{\theta,M}s^2$ on bounded intervals
and $\tr(e^{uV}-I)\le ue^{u\|V\|}\tr V$.
\end{proof}

If a realization splits as $A_i=B_i\oplus C_i$, its two variance
operators split in the same way. The numerator in
\eqref{eq:compact-cosh} is the sum of the two nonnegative
numerators. Thus passing to a common norm-preserving reducing
summand improves every one of these bounds together, at every
amplification, without changing the rounding law.

\section{Physical covariance profiles on every binary polytope}
\label{sec:profiles}
The finite classification provides a diagonal lower bound for a
shorted covariance. That bound permits a continuous process to
control a physical map while retaining the matrix inequalities.

For a binary polytope $P$, fix positive admissible weights $c_i$
and a linear map $B:\R^n\to E$ to a finite-dimensional real
Hilbert space. On a face with tangent $H$, define
\begin{equation}
 D_c(z)=\diag\{z_i(1-z_i)/c_i\},\quad
 Q(z)=\short_H D_c(z),\quad S(z)=BQ(z)B^*.
 \label{eq:profile-short}
\end{equation}
Fixed coordinates are deleted. Let $\lambda>0$ satisfy, at every
relative interior point of every face under consideration,
\begin{equation}
 \frac{\|BQ(z)e_i\|^2}{Q(z)_{ii}}\le\lambda
 \qquad(i\text{ active}).\label{eq:profile-lambda}
\end{equation}
One may always take $\lambda=\|B\|^2/(4\min_i c_i)$; a smaller
bound retains more of the physical geometry.

\begin{maintheorem}[Physical profiles with matrix comparisons]
\label{thm:profile}
Let $f:[0,\infty)\to[0,\infty)$ be operator monotone, with
$f(0)=0$ and $f'(0+)=1$. Put $\gamma=f'(\lambda)>0$.
Every $x\in P$ is the mean of a vertex law for which
\begin{equation}
 \boxed{\quad
 \Cov(B(X-x))\preceq\gamma^{-1}f(S(x)).
 \quad}\label{eq:physical-profile}
\end{equation}
The same law satisfies every matrix, quantum, entropy and
Bernoulli comparison above at weights $c_i\gamma$.
It is generated by a continuous martingale and obeys the
conditional versions on every remaining face. In particular,
\begin{equation}
 H(\mu_x)\ge\gamma\sum_ic_i h(x_i),\qquad
 \E\tau\le\frac2\gamma\sum_i h(x_i),
 \label{eq:profile-entropy-clock}
\end{equation}
where $h(p)=-p\log p-(1-p)\log(1-p)$.
\end{maintheorem}

\subsection{The shorted-matrix drift}
For fixed $H$, the variational formula
\begin{equation}
 v^*Qv=\inf_{w\in H^\perp}(v+w)^*D_c(v+w)
 \label{eq:short-variational}
\end{equation}
proves monotonicity and concavity in $D_c$.
If the rows of $A_0$ span $H^\perp$ on the active coordinates,
\[
 Q=D_c-D_cA_0^*(A_0D_cA_0^*)^{-1}A_0D_c=R D_cR^*,
 \quad R=I-D_cA_0^*(A_0D_cA_0^*)^{-1}A_0.
\]
Differentiation gives $DQ[D_1]=RD_1R^*$. Consequently, for every
tangent $h$,
\begin{equation}
 -\tfrac12D^2Q[h,h]\succeq
 R\diag(h_i^2/c_i)R^*.\label{eq:short-hessian}
\end{equation}
The additional second derivative from the concavity in $D_c$
has the same sign.

The finite kernel of Theorem~\ref{thm:edge}, started at $z$,
has covariance $C_z$ with range in $H$, diagonal
$z_i(1-z_i)$ and $C_z\preceq D_c(z)$. By the defining maximal
property of the shorted matrix, $C_z\preceq Q(z)$. Thus
\begin{equation}
 Q(z)_{ii}\ge z_i(1-z_i).\label{eq:short-diagonal}
\end{equation}
This step uses only the feasible edge weights. No matroid
representation of $H$ is required.
Also $Q\preceq D_c\preceq I/(4\min c_i)$, which proves the
stated general choice of $\lambda$ by $Q^2\preceq\|Q\|Q$.

\subsection{Choosing the covariance}
The normalized L\"owner representation \cite[Corollary~5.1]{Hansen}
is
\begin{equation}
 f(t)=b_0t+\int_{(0,\infty)}\frac{at}{a+t}\,\nu(da),
 \qquad b_0+\nu((0,\infty))=1.\label{eq:loewner}
\end{equation}
It shows that $f$ is operator concave and analytic on
$(0,\infty)$, while $f'$ is positive, decreasing, convex and at
most one. Choose the tangent covariance
\begin{equation}
 U=Q^{1/2}f'(Q^{1/2}B^*BQ^{1/2})Q^{1/2}.
 \label{eq:chosen-U}
\end{equation}
Jensen's inequality for the scalar spectral measure at
$Q^{1/2}e_i$, followed by \eqref{eq:profile-lambda} and
\eqref{eq:short-diagonal}, gives
\[
 U_{ii}\ge Q_{ii}f'\left(\frac{\|BQe_i\|^2}{Q_{ii}}\right)
       \ge\gamma z_i(1-z_i).
\]
Since $U\preceq Q\preceq D_c$, it follows that
\begin{equation}
 U\preceq\diag\{U_{ii}/(c_i\gamma)\}.
 \label{eq:profile-cone}
\end{equation}
Thus the local matrix theorem applies at the stated weights.

Set $\Psi(z)=f(S(z))$. Operator concavity, positivity of the
Fr\'echet derivative of an operator-monotone function, and
\eqref{eq:short-hessian} give
\begin{align}
 -\tfrac12D^2\Psi[U]
 &\succeq Df(S)[BR\diag(U_{ii}/c_i)R^*B^*]\
 &\succeq\gamma Df(S)[S]
  =\gamma Sf'(S)=\gamma BUB^*.
 \label{eq:profile-drift}
\end{align}
The last identity follows by singular-value decomposition of
$BQ^{1/2}$. It is the reason for the choice \eqref{eq:chosen-U}:
the derivative paid by the potential is the physical covariance
accumulated by the process.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
 \node[draw=Teal,thick,rounded corners,fill=Pale,text width=5.5cm,
       inner sep=9pt,align=center] (state) at (0,0)
 {$Q=\short_H\diag\{z_i(1-z_i)/c_i\}$\\[5pt]
  $Q_{ii}\ge z_i(1-z_i)$};
 \node[draw=Purple,thick,rounded corners,fill=Pale,text width=5.8cm,
       inner sep=9pt,align=center] (motion) at (7,0)
 {$U=Q^{1/2}f'(Q^{1/2}B^*BQ^{1/2})Q^{1/2}$\\[5pt]
  $U\preceq\diag\{U_{ii}/(c_i\gamma)\}$};
 \node[draw=Ink,thick,rounded corners,inner sep=9pt] (budget) at (3.5,-2)
 {$\displaystyle f(BQ_tB^*)+\gamma\int_0^t BU_sB^*\,ds
       \quad\text{has nonpositive matrix drift}$};
 \draw[->,thick] (state.east)--(motion.west);
 \draw[->,thick] (state.south)--(budget.north west);
 \draw[->,thick] (motion.south)--(budget.north east);
\end{tikzpicture}
\caption{A shorted covariance respects the feasible tangent. Its
concave physical potential pays for the entire remaining quadratic
variation, while the same covariance satisfies the matrix-information
criterion. The conclusion is a covariance profile.}
\label{fig:physical-budget}
\end{figure}

\subsection{Faces, termination and conditional bounds}
On a fixed relative interior, $Q$ is positive definite on $H$.
The matrix $S$ has fixed range $B(H)$, and the Gram matrix in
\eqref{eq:chosen-U} has constant rank. Its positive spectral
calculus and its kernel projection are smooth locally, including
when $f''(0+)$ is infinite. Run the diffusion with covariance $U$
until it reaches a smaller face and restart with that tangent.
The coefficients are bounded, and standard localization gives a
continuous solution up to each face boundary.

Binary entropy has drift
\[
 -\frac12\sum_i\frac{U_{ii}}{z_i(1-z_i)}\le-\gamma m/2,
\]
where $m\ge1$ on a nontrivial face. Stop on compact subfaces and
use the nonnegative entropy as a clock. Letting the compact sets
increase proves the expected time bound in
\eqref{eq:profile-entropy-clock}; it also proves finite boundary
hitting time. There are at most $\dim F_P(x)$ face drops. Bounded
martingale convergence preserves the initial mean.

At a face change, shorting to the smaller tangent decreases $Q$.
For a possibly singular boundary value, $D_c(z_t)\succeq
(1-\varepsilon)D_c(z_{\partial})$ near the boundary on its
positive coordinates. Hence monotonicity gives
$\liminf Q_{\rm old}\succeq\short_{H_{\rm new}}D_c(z_{\partial})$.
Operator monotonicity and continuity therefore decrease $f(S)$. Equation
\eqref{eq:profile-drift} therefore says that
$\Psi(Z_t)+\gamma\int_0^t BU_sB^*ds$ is a matrix
supermartingale. At a vertex $\Psi=0$. The martingale isometry,
tested against every physical vector, proves
\eqref{eq:physical-profile}. Restarting after a stopping time
proves the conditional bound with the current point and face.
The local matrix theorem and its entropy consequence finish
Theorem~\ref{thm:profile}.

Alternatively, approximate the probability measure in
\eqref{eq:loewner} by finite mixtures of resolvents, with the
linear term represented by an atom at infinity. A subsequence
of finite vertex laws retains the mean, physical covariance and
every matrix test. This argument gives all terminal assertions
without requiring convergence of the diffusions.

\subsection{Matroid bases and an intrinsic exchange bound}
Let $P$ be a matroid base polytope and let $\Delta$ bound
$\|B(e_i-e_j)\|$ for exchanges in the initial face. Take $c_i=1/2$.
Write $D_0=\diag(z_i(1-z_i))$ and $Q_0=\short_H D_0$; then
$Q=2Q_0$. On a connected component $C$ of the face matroid,
$H$ is the zero-sum space. If $d_i=z_i(1-z_i)$ and
$s_C=\sum_{i\in C}d_i$, then
\[
 BQ_0e_i=d_i\sum_{j\in C\setminus\{i\}}
                \frac{d_j}{s_C}B(e_i-e_j),\qquad
 (Q_0)_{ii}=d_i(1-d_i/s_C).
\]
Consequently $\|BQ_0e_i\|\le\Delta(Q_0)_{ii}$ and
\[
 \frac{\|BQe_i\|^2}{Q_{ii}}
       \le2\Delta^2(Q_0)_{ii}\le\Delta^2/2.
\]
When $\Delta=0$, the physical map is constant on the face and
the finite edge law gives zero physical error. For $\Delta>0$,
take $\lambda=\Delta^2/2$. A resolvent
$f(t)=\lambda t/(\lambda+t)$ has $\gamma=1/4$, and gives
\begin{equation}
 \Cov(B(X-x))\preceq
 4\lambda S_x(\lambda I+S_x)^{-1}\preceq2\Delta^2I,
 \qquad S_x=2BQ_0(x)B^*.
 \label{eq:matroid-cap}
\end{equation}
The same law retains all matrix and quantum inequalities at
weight $1/8$, including $H(\mu_x)\ge\tfrac18\sum_i h(x_i)$.
All original tight base constraints remain fixed.

One can also keep the larger information weight $2/9$.
Write $S_0=BQ_0(x)B^*$ and choose
$f(t)=\Delta^2t/(\Delta^2+t)$, so $\gamma=4/9$. Then
\begin{equation}
 \Cov(B(X-x))\preceq
 \frac92\Delta^2 S_0(\Delta^2I+2S_0)^{-1}
 \preceq\frac94\Delta^2I,
 \qquad\text{information weight }\frac29.
 \label{eq:retained-profile}
\end{equation}
This law retains all the matrix, quantum, entropy and conditional
comparisons of Theorem~\ref{thm:profile}.

The continuous profile $f(t)=a\log(1+t/a)$ also satisfies the
hypotheses, since
\[
 a\log(1+t/a)=\int_a^\infty\frac{st}{s+t}\frac{a}{s^2}\,ds.
\]
For every binary polytope it gives
\[
 \Cov(B(X-x))\preceq(a+\lambda)\log(I+S_x/a),
 \qquad\text{information weights }\frac{c_i a}{a+\lambda}.
\]

\subsection{Coupled covariance capacities}
Parallel addition also combines a feasible covariance with a
posterior covariance on one process. For positive matrices,
$A:B=(A^{-1}+B^{-1})^{-1}$; positive regularization defines
the singular case \cite{AndersonDuffin}.

\begin{proposition}[A conditional covariance budget]\label{prop:parallel}
Let $Z$ be a continuous cube martingale with covariance density
$U$, and put $D_t=\diag(Z_i(t)(1-Z_i(t)))$.
Let $H_t$ be its current feasible-face tangent, with
$\ran U_t\subset H_t\subset\ran D_t$, and
$U_t\preceq\kappa\diag U_t$. Suppose $H_t$ decreases at finitely
many face changes. Let $T_t\succ0$ be a continuous matrix
semimartingale on the same stopped interval, with drift at most
$-U_t\,dt$. Its noise may be correlated with $Z$. For $a,b>0$, put
\[
 Q_t=\short_{H_t}\bigl((D_t/a):(T_t/b)\bigr).
\]
Then, for stopping times $\sigma\le\tau$,
\begin{equation}
 -\operatorname{drift}Q_t\succeq\frac{U_t}{a\kappa+b}\,dt,
 \qquad
 \E[(Z_\tau-Z_\sigma)(Z_\tau-Z_\sigma)^*
          \mid\mathcal F_\sigma]\preceq(a\kappa+b)Q_\sigma.
 \label{eq:parallel-budget}
\end{equation}
Every $a,b>0$ works on this same process.
\end{proposition}
\begin{proof}
On a fixed face, let $J$ embed its tangent isometrically. Then
\[
 Q=J[J^*(aD^\dagger+bT^{-1})J]^{-1}J^*,\qquad
 v^*Qv=\inf_{P_H(u+w)=P_Hv}
       \{a^{-1}u^*Du+b^{-1}w^*Tw\}.
\]
Here $D^\dagger$ inverts the active coordinates, while $T^{-1}$
is compressed from the full matrix. The variational formula
proves joint operator concavity, so it includes all correlated
quadratic-variation terms. Since the drift of $D$ is
$-\diag U$, differentiation gives
\[
 -\operatorname{drift}Q\succeq
 aQD^\dagger\diag U D^\dagger Q+bQT^{-1}UT^{-1}Q.
\]
Set $R=aQD^\dagger$ and $S=bQT^{-1}$. The inverse formula
gives $(R+S)|_H=I_H$. Weighted Cauchy--Schwarz and
$U\preceq\kappa\diag U$ imply
\[
 U\preceq(a\kappa+b)
 \left\{\frac{RUR^*}{a\kappa}+\frac{SUS^*}{b}\right\}
 \preceq(a\kappa+b)
 \left\{\frac{R\diag U R^*}{a}+\frac{SUS^*}{b}\right\}.
\]
This proves the drift bound. Fixed coordinates have zero
quadratic variation; regularization and restriction to the next
tangent preserve the inequality. Thus
$Q+\int U/(a\kappa+b)$ is a nonnegative matrix local
supermartingale. Conditional localization, Fatou and the
martingale isometry prove the stopping-time assertion.
\end{proof}

For a physical map $B$, set $S_t=BQ_tB^*$.
Operator concavity and monotonicity give
$-\operatorname{drift}f(S_t)\succeq
Df(S_t)[BU_tB^*]dt/(a\kappa+b)$.
For $f(s)=\ell s/(\ell+s)$ this is
\begin{equation}
 \E\left[\int_\sigma^\tau
 \ell^2(\ell I+S_t)^{-1}BU_tB^*(\ell I+S_t)^{-1}dt
 \,\middle|\,\mathcal F_\sigma\right]
 \preceq(a\kappa+b)\ell S_\sigma(\ell I+S_\sigma)^{-1}.
 \label{eq:filtered-budget}
\end{equation}
Hence the adapted stochastic integral
$\int\ell(\ell I+S_t)^{-1}B\,dZ_t$ has a conditional
covariance bound across all face changes. A posterior with
$d\Sigma_t=\text{martingale part}-\varepsilon^2U_tdt$
fits the proposition through $T_t=\Sigma_t/\varepsilon^2$.
For a singular posterior use $T_t=\Sigma_t/\varepsilon^2+\delta I$
and let $\delta\downarrow0$ after stopping and localization.

\section{One or two resolvents suffice}\label{sec:optimization}
Fix a positive linear functional $\Lambda$ on the physical
covariance matrices. For $a\in[0,\infty]$, put
\[
 q(a)=\left(\frac a{a+\lambda}\right)^2,\qquad
 R(a)=\Lambda\{aS_x(aI+S_x)^{-1}\}.
\]
The endpoint values are $(q(0),R(0))=(0,0)$ and
$(q(\infty),R(\infty))=(1,\Lambda(S_x))$.

\begin{corollary}[Optimizing the profile]\label{cor:optimization}
Among the profiles in Theorem~\ref{thm:profile}, the infimum of
the proved bound on $\Lambda(\Cov(B(X-x)))$ is
\[
 \inf_{a\in(0,\infty]}R(a)/q(a).
\]
One resolvent or the linear endpoint attains or approaches it.
If $\gamma\in(0,1]$ is fixed, the best bound is
\begin{equation}
 \frac1\gamma\min_{\pi}
 \left\{\int R(a)\,\pi(da):\pi\text{ a probability measure},
                           \ \int q(a)\,\pi(da)=\gamma\right\}.
 \label{eq:two-resolvents}
\end{equation}
An optimizing measure in this compact problem uses at most two
points. Endpoint zero is interpreted as a limit of admissible
positive-parameter profiles with the same $\gamma$.
\end{corollary}
\begin{proof}
Representation \eqref{eq:loewner} makes the risk bound
$\int R\,d\pi/\int q\,d\pi$. Reweight by $q$ to express it as
an average of $R/q$, proving the first assertion. At fixed
$\gamma$, the denominator is fixed. Since $q$ is a continuous
increasing bijection onto $[0,1]$, the numerator minimum is the
lower convex envelope of $R\circ q^{-1}$ at $\gamma$.
A supporting chord uses at most two points. If a positive mass
is placed at zero, the other point has $q>\gamma$. Replace zero
by a small positive point and adjust the two masses to retain
the $q$-moment. Terminal-law compactness preserves the limiting
covariance and every matrix comparison at weights $c_i\gamma$.
The limiting function may have lost part of its derivative at
zero, so the assertion concerns the limiting law.
\end{proof}

A uniform scalar cap also has a closed answer within this method:
\[
 \inf_a\frac{a}{q(a)}
 =\inf_a\frac{(a+\lambda)^2}{a}=4\lambda,
 \qquad a=\lambda,\quad\gamma=1/4.
\]
For a mixture, a finite cap is
$\int a\,d\pi/\int q\,d\pi$, and the pointwise inequality
$a/q(a)\ge4\lambda$ proves that no mixture improves this
profile bound.

\section{Hard events, prescribed means and information}\label{sec:repair}
The preceding laws can be conditioned on a hard event. The
selected mean must then be restored. The same construction keeps
track of the information cost.

\begin{theorem}[Information through mean repair]\label{thm:repair}
Suppose for every $z\in P$ a mean-$z$ vertex law $\mu_z$ obeys
\eqref{eq:matrix-bl} at fixed weights $c_j$, and
\[
 \mu_z\{A(V-z)\in K\}\ge\alpha>0,
\]
where $K$ is closed, convex and symmetric. Every $x\in P$ has a
vertex law $\nu$ of mean $x$, supported in its minimal face,
for which $A(V-x)\in2K$ and
\begin{equation}
 H(\nu)\ge\sum_jc_jH(p_j(x))-\log(1/\alpha).
 \label{eq:repair-entropy}
\end{equation}
There is one point $z^*\in P$ such that all matrix tests satisfy
\begin{equation}
 \E_\nu\tr e^{J+\sum_jc_j\log F_j(Y_j)}
 \le\alpha^{-1}\tr e^{J+\sum_jc_j\log\sum_a p_j(z^*)_aF_j(a)}.
 \label{eq:repair-matrix}
\end{equation}
For every classical--quantum state with classical marginal $\nu$,
\begin{equation}
 \sum_jc_jI(Y_j:Q)\le I(V:Q)+\log(1/\alpha).
 \label{eq:repair-quantum}
\end{equation}
\end{theorem}
\begin{proof}
Triangulate the minimal face of $x$, respecting its faces, with
mesh tending to zero. At each triangulation vertex $z_j$,
condition $\mu_{z_j}$ on its good event and let $t_j$ be the
selected mean. Affine interpolation of $z_j\mapsto t_j$ maps
every face into itself and is onto. Its boundary map is
homotopic to the identity through their straight-line homotopy,
so it has degree one. Apply the same argument inside a boundary
face when needed.

Choose a simplex whose interpolated image contains $x$. Mix its
selected laws with the corresponding barycentric weights, and
mix the unselected laws with the same weights. Along one
subsequence their laws converge to $\nu,\mu^*$, while all source
vertices converge to a common $z^*$. Then
\begin{equation}
 \E_\nu V=x,\quad\E_{\mu^*}V=z^*,\quad
 \nu\le\alpha^{-1}\mu^*,\quad
 A(V-z^*)\in K\quad(\nu\text{-a.s.}).
 \label{eq:common-domination}
\end{equation}
The final hard support follows because $A(x-z^*)\in K$.
Each matrix test passes through the same finite-law limit,
proving \eqref{eq:repair-matrix}.

The atom inequality for $\mu^*$ gives
\[
 \nu(v)\le\alpha^{-1}\prod_jp_j(z^*)_{\ell_j(v)}^{c_j}.
\]
Average its negative logarithm under $\nu$. Cross-entropy is
entropy plus relative entropy, so
\[
 H(\nu)\ge\sum_jc_j\{H(p_j(x))+
                D(p_j(x)\Vert p_j(z^*))\}-\log(1/\alpha),
\]
which proves \eqref{eq:repair-entropy}, including boundary
coordinates by the limiting atom inequality.
For quantum states, use the Gibbs proof of
Theorem~\ref{thm:quantum} with the reference
$\nu\otimes\rho_Q$ and partition bound $\alpha^{-1}$.
This gives the same sum of marginal relative entropies with
reference $p_j(z^*)\otimes\rho_Q$. If the classical marginal is
$\nu$, these equal $I(Y_j:Q)+D(p_j(x)\Vert p_j(z^*))$.
Drop the nonnegative last terms. Singular states follow by the
same common positive regularization as before.
\end{proof}

\begin{proposition}[A common Gaussian reference through selection]
\label{prop:gaussian-repair}
If the source laws in Theorem~\ref{thm:repair} also satisfy
$L(V-z)\cx G_\Sigma$ for one fixed centered Gaussian, then the
same repaired law satisfies
\begin{equation}
 L(V-x)\cx C\sqrt{\log(2/\alpha)}\,G_\Sigma.
 \label{eq:rare-gaussian}
\end{equation}
Its common shift $m=L(x-z^*)$ obeys
\begin{equation}
 m\in\beta(\alpha)\Sigma^{1/2}B_2,\qquad
 \beta(\alpha)=\frac{\varphi(\Phi^{-1}(\alpha))}{\alpha},
 \quad\beta(1)=0,
 \label{eq:trim-shift}
\end{equation}
where $\varphi,\Phi$ are the standard Gaussian density and
cdf. If $A=RL$, the hard support improves to
\[
 A(V-x)\in K-Rm
 \subset K+\bigl(K\cap\beta(\alpha)
                    (R\Sigma R^*)^{1/2}B_2\bigr).
\]
One joint covariance controls all shifts and retains every
independent block of the reference.
\end{proposition}
\begin{proof}
Under $\mu^*$ put $W=L(V-z^*)$. Common domination
\eqref{eq:common-domination} gives, for every scalar projection
with variance proxy $s^2$, the selected tail
\[
 \PP_\nu\{|Z|>t\}\le\min\{1,(2/\alpha)e^{-t^2/(2s^2)}\}.
\]
Writing $\ell=\log(2/\alpha)$, integration yields
\[
 \E_\nu e^{Z^2/(10\ell s^2)}
 \le e^{1/5}\{1+(5\ell-1)^{-1}\}<2.
\]
Symmetrization with an independent copy and expansion of even
moments give
$\E_\nu e^{t(Z-\E Z)}\le e^{80\ell t^2s^2}$.
Apply the subgaussian convex-order theorem on $\ran\Sigma$ to
obtain \eqref{eq:rare-gaussian}; singular directions vanish.

For each unit direction, domination and the convex call test give
\[
 \langle u,m\rangle\le
 \inf_t\{t+\alpha^{-1}\E(sG-t)_+\}=s\beta(\alpha).
\]
The minimum occurs at $t=s\Phi^{-1}(1-\alpha)$. This proves the
joint ellipsoidal bound. The selected support already gives
$Rm\in K$, proving the refined hard set. At $\alpha=1$ the
original comparison is retained and the shift is zero.
\end{proof}

The square-root logarithmic cost has the right order. A uniform
sign vector is dominated in convex order by
$\sqrt{\pi/2}\,G_n$. Condition it on its two constant signings,
an event of probability $2^{1-n}$. The conditional variance in
the normalized all-ones direction is $n$, forcing a Gaussian
scale of order $\sqrt{\log(1/\alpha)}$.

\section{The cost of prescribing the terminal law}\label{sec:codes}
The edge criterion allows the law to depend on the mean. Even on the
full cube, prescribing the law changes the problem. Call a weight vector
\emph{static} for a law if it satisfies \eqref{eq:matrix-bl} for the
coordinate observations. Call it \emph{dynamic} if a continuous
martingale from the mean to that law satisfies
$U\preceq\diag(U_{ii}/c_i)$, omitting zero weights.

\begin{theorem}[The exact matrix region of a code]\label{codes:static}
Let $V$ be uniform on a binary linear code $C$ of length $d$ with
no constant coordinate. For $A\subseteq[d]$ let $r(A)$ be the dimension
of the projection of $C$ onto $A$. The static region, for arbitrary
matrix sizes and offsets, is exactly
\[
             c\ge0,\qquad \sum_{i\in A}c_i\le r(A)
                          \quad(A\subseteq[d]).
\]
The same region is obtained with scalar tests.
\end{theorem}
\begin{proof}
Testing the event that all bits in $A$ vanish gives
$2^{-r(A)}\le 2^{-\sum_{i\in A}c_i}$ by approximation.
The polytope displayed above is the convex hull of independent-set
indicators for the columns of a generator matrix. Indeed, to maximize a
linear form discard negative coefficients and scan the rest in decreasing
order, keeping each independent addition. This saturates every prefix
bound, hence the objective by summation by parts.

For an independent set $S$ the reference bits are independent. Data
processing and subadditivity of conditional entropy with quantum memory
give
\[
 D(\rho_{VQ}\Vert\mu\otimes\rho_Q)
 \ge |S|\log 2-H(V_S\mid Q)
 \ge \sum_{i\in S} D(\rho_{V_iQ}\Vert p_i\otimes\rho_Q).
\]
The second inequality follows by the chain rule and strong
subadditivity. Averaging gives \eqref{eq:quantum-bl}. To see directly
why this implies the required matrix comparison, put
$B_i=\sum_a p_i(a) F_i(a)$. Joint convexity of relative entropy
applied to the pairs $(\rho_{i,a},p_i(a) F_i(a))$ gives
\[
 \sum_a\tr\rho_{i,a}\log F_i(a)
 \le D(\rho_{V_iQ}\Vert p_i\otimes\rho_Q)+\tr\rho_Q\log B_i.
\]
Here $\rho_{i,a}$ denotes the $a$-block of the marginal and the
trace-log expression for $D$ extends to unequal traces.
In the Gibbs formula for the logarithm of the left side of
\eqref{eq:matrix-bl}, the entropy term is
$H(\rho_Q)-D(\rho_{VQ}\Vert\mu\otimes\rho_Q)$. Substitution bounds
the objective by $H(\rho_Q)+\tr\rho_Q(J+\sum_i c_i\log B_i)$.
Maximizing gives the claim.
\end{proof}

\begin{theorem}[A necessary neighbour and a matching construction]\label{codes:dynamic}
For a nonconstant binary terminal law, each support point $v$ must
have a distinct support point $w$ with
$\sum_{i:v_i\ne w_i}c_i\le1$ for the weights to be dynamic.
For the uniform law on $C$, it suffices that the codewords of
weighted Hamming weight at most one span $C$. In particular if words of
minimum distance $D$ span $C$, the largest dynamic common weight is $1/D$.
\end{theorem}
\begin{proof}
Fix a support point $v$ and let $b$ be its minimum weighted distance
to the other support points. At a deterministic time condition on the
past. Write $\nu$ for the posterior, $\eta=1-\nu(v)$ and
$p_i=\nu\{V_i\ne v_i\}$. The conditional version of
Theorem~\ref{thm:local} and \eqref{eq:entropy-bound} imply
\[
 b\eta\log(1/\eta)\le\sum_i c_i h(p_i)
 \le H(\nu)\le h(\eta)+\eta\log(|\supp\mu|-1),
\]
where $h$ is binary entropy in nats. Indeed $p_i\le\eta$ and
$\sum c_i p_i\ge b\eta$. For $b>1$ this excludes an interval
$0<\eta<\eta_0$. But the distance of the martingale to $v$ in
$\ell^1$ is $\sum_i p_i\in[\eta,d\eta]$. Apply the exclusion
simultaneously at rational times. Continuity now prevents convergence
to $v$ from the starting mean.

Conversely, choose a basis of short words and expose the independent
fair coefficients successively. At each split, interpolate between
the two conditional means by a scalar Brownian motion from $1/2$
stopped at $0$ or $1$. The two means differ only on the current
word's support. The rank-one criterion proves admissibility, and the
last split gives the prescribed law.
\end{proof}

\begin{theorem}[The exact continuous region]\label{codes:peel}
For the uniform law on a linear code the weights are dynamic if and
only if every nonzero puncturing $C|_A$ contains a nonzero word of
weighted Hamming weight at most one. Here puncturing means keeping
just the coordinates in $A$, and $A$ may be the entire coordinate set.
In particular, for a nonconstant code the optimal common weight is
\[
      \left(\max_{A:r(A)>0} d_{\min}(C|_A)\right)^{-1}.
\]
Both this assertion and Theorem~\ref{codes:static} hold over every
finite field, using categorical observations and \eqref{eq:block-cone}.
\end{theorem}
\begin{proof}
A coordinate projection preserves the covariance bound and takes the
uniform law to the uniform law of the image. Apply the necessary
neighbour condition at zero. In a larger alphabet replace the distance
of a binary mean to the vertex by the sum of the conditional
probabilities of a wrong letter. Entropy of a letter dominates the
entropy of this binary indicator, so the same exclusion holds.

For sufficiency take a nonzero short word with support $S$.
The projection to $A=S^c$ inherits the criterion, hence admits
rounding by induction on length. During this first martingale keep
each categorical mean in $S$ at the uniform distribution. Indeed,
over every projected word the fibre is an affine translate of the
kernel, and addition of multiples of the short word makes each letter
in $S$ uniform on the fibre. After revealing the projected word, expose
the uniform fibre by scalar binary splits. Each such motion changes
only blocks in $S$, whose total weight is at most one. This also
proves the construction when the projection is zero. For the static
statement replace $\log2$ by the logarithm of the field size and
use generator columns over that field.
\end{proof}

The proof gives a greedy decision procedure with a minimum-word oracle.
Any admissible short word may be chosen. A failure at any stage
exhibits an obstructing projection. In particular short words need
not span the original code. Over the binary field the code generated
by $110$ and $101$ with weights $(1/4,1/4,1)$ admits rounding by
deleting the first two coordinates, although only $110$ is short
among its nonzero words. The converse pitfall is the direct sum of a
free bit and a repetition pair at weight one: its minimum distance
is one but the repetition projection prevents continuous rounding.

\begin{corollary}[Cut spaces]\label{codes:cuts}
For uniform binary cuts of a finite loopless graph the dynamic
criterion is equivalent to the existence of a recursive partition
into singletons, each split crossing total edge weight at most one
inside the current part. The optimum common weight is the reciprocal
of the largest edge connectivity of a nontrivial connected subgraph,
provided the graph has an edge.
\end{corollary}
\begin{proof}
Keeping a set of edges gives exactly the cut space of that subgraph.
Its minimum nonempty cut is the least over its nontrivial connected
components. Apply Theorem~\ref{codes:peel}, splitting disconnected
parts for free. Conversely the first split separating vertices of any
connected subgraph exhibits a cut of that subgraph of weight at most
one.
\end{proof}

\begin{corollary}[A linear separation on the cube]\label{codes:gap}
On the even-parity code of length $d\ge3$ the two optimal weights are
$(d-1)/d$ and $1/2$. Over all nonconstant laws on the $d$-cube the
largest ratio of static to dynamic common weight has order $d$.
\end{corollary}
\begin{proof}
For parity, deleting any coordinate leaves independent bits and
weight-two words span. For $d=2k$ use the code $(u,uM)$ with $M$
uniform in $\mathrm{GL}_k(\mathbb F_2)$. Its two bases give static
weight $1/2$, optimal by dimension. The expected number of nonzero
words of weight at most $2k/10$ is bounded by
\[
 \frac{\sum_{j\le 2k/10}\binom{2k}{j}}{2^k-1}
 \le\frac{\exp(2k h(1/10))}{2^k-1}=o(1).
\]
Indeed each fixed nonzero $uM$ is uniform over nonzero vectors as $M$
varies. Thus some code has dynamic weight at most $5/k$. A constant
extra bit handles odd lengths. Conversely any law can be exposed by
successive binary splits as above at weight $1/d$, and any varying bit
forces static weight at most one.
\end{proof}

All these static optima obey the edge criterion of the ambient cube.
Thus the failure of martingale representation persists under that
criterion, even when every matrix test is imposed.

\begin{research}\label{question:representation}
For a nonuniform law on a linear code, what conditions on the
conditional marginals of the fibres replace uniformity in the
puncturing criterion? Is there an exact test on a finite collection
of projections?
\end{research}

\end{document}